\documentclass[11pt,reqno]{amsart}
\usepackage{amscd,amsthm,amsfonts,amssymb,amsmath,mathtools}
\usepackage[colorlinks=true]{hyperref}
\usepackage{fullpage}
\usepackage[all]{xy}
\usepackage{supertabular}
\usepackage{lmodern}
\hypersetup{pdfauthor={},pdftitle={L-functions and the ABC conjecture}}

    \newcommand{\BC}{{\mathbb {C}}} 
     \newcommand{\BF}{{\mathbb {F}}}

    \newcommand{\BQ}{{\mathbb {Q}}} \newcommand{\BR}{{\mathbb {R}}}

     \newcommand{\BZ}{{\mathbb {Z}}}

    \newcommand{\Ad}{{\mathrm{Ad}}}

    \renewcommand{\Im}{\operatorname{Im}}

     \newcommand{\rank}{\operatorname{rank}}

    \renewcommand{\mod}{\ \mathrm{mod}\ }\renewcommand{\Re}{\operatorname{Re}}

    \newcommand{\Res}{\operatorname{Res}}

    \newcommand{\Sym}{{\mathrm{Sym}}}

    \newcommand*\xbar[1]{%
   \hbox{%
     \vbox{%
       \hrule height 0.5pt 
       \kern0.3ex
       \hbox{%
         \kern -0.05em
         \ensuremath{#1}%
         \kern -0.05em
       }%
     }%
   }%
}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{mcy}{"58}

\DeclareMathOperator{\rad}{rad}
\DeclareFontFamily{U}{wncyr}{}
\DeclareFontShape{U}{wncyr}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{cyrletters}{U}{wncyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{cyrletters}{88}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{tfm:wncyr10/X}{0428}\fi
\newcommand{\Q}{\mathbb Q}

\newtheorem{thm}{Theorem}[section]

\newtheorem{hyp}[thm]{Hypothesis}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{conj}[thm]{Conjecture}

\theoremstyle{remark}
\newtheorem{remark}[thm]{Remark}
\numberwithin{equation}{section}

\begin{document}
\addtolength{\footskip}{11pt}

\title{$L$-functions and the $ABC$ conjecture}
\author{Jiamin Li, Jianya Liu \& Shuai Zhai}

\address{Jiamin Li\\
Mathematical Research Center\\
Shandong University\\
Jinan, Shandong 250100\\
P. R. China}
\email{lijiamin@mail.sdu.edu.cn}
\address{Jianya Liu\\
State Key Laboratory of Cryptography and Digital Economy Security \& Mathematical Research Center\\
Shandong University\\
Jinan, Shandong 250100\\
P. R. China}
\email{jyliu@sdu.edu.cn}

\address{Shuai Zhai\\
Mathematical Research Center\\
Shandong University\\
Jinan, Shandong 250100\\
P. R. China}
\email{zhai@sdu.edu.cn}


\begin{abstract}
We believe that a unifying mathematical picture is beginning to emerge. Riemann's zeta function is initially defined by a Dirichlet series in one variable. The substitution $s\mapsto1-s$ in its functional equation generates a group of order two. For suitably constructed multiple Dirichlet series, the corresponding substitutions may generate larger finite groups.

We propose a general framework  to problems in prime distribution and Diophantine equations by combining the projection method with the theory of Weyl group multiple Dirichlet series. As an application, we give a conditional proof of the $abc$ conjecture. Assuming a Lindel\"of-type bound for a double Dirichlet series, we show that every elliptic curve over $\BQ$ has a quadratic twist with a small twisting parameter and a sufficiently large central $L$-value. We then apply the Birch--Swinnerton-Dyer exact formula and the Goldfeld--Szpiro conjecture to such a twist of the Frey curve. 

Further examples will be discussed in future work. 
\end{abstract}

\maketitle


\section{Introduction}

We believe that a unifying mathematical picture is beginning to emerge. Riemann's zeta function is initially defined by a Dirichlet series in one variable. The substitution $s\mapsto1-s$ in its functional equation generates a group of order two. For suitably constructed multiple Dirichlet series, the corresponding substitutions may generate larger finite groups.

In this paper we propose a general framework combining the projection method with multiple Dirichlet series. We hope to apply it to a wide range of problems concerning the distribution of primes and Diophantine equations. Two of the present authors \cite{LiLiuGoldbach} introduced the projection method in their work on the Goldbach conjecture. Here we apply it to the $abc$ conjecture.

Let $a,b,c$ be coprime positive integers with $a+b=c$, and put 
$$R=\rad(abc)=\prod_{p\mid abc}p.$$
The $abc$ conjecture, formulated by Masser--Oesterl\'e, relates the size of a sum to the primes dividing its terms. It asserts that
$$c\ll_\varepsilon R^{1+\varepsilon}$$ 
for any $\varepsilon>0$.

The $abc$ conjecture would place strong restrictions on solutions to Diophantine equations involving perfect powers. For example, for fixed integers $p,q,r\ge 2$ satisfying $1/p+1/q+1/r<1$, it would imply that $x^p+y^q=z^r$ has only finitely many solutions in pairwise coprime positive integers. Indeed, the $abc$ conjecture gives
$$
 z^r\ll_\varepsilon (xyz)^{1+\varepsilon}
 \le (z^r)^{(1/p+1/q+1/r)(1+\varepsilon)}.
$$
Taking $\varepsilon$ sufficiently small, we obtain a bound for $z$ and hence for $x$ and $y$.

Let $E$ be an elliptic curve defined over $\BQ$ with conductor $N_E$. We take any global minimal Weierstrass equation for $E$ and write $\Delta_E$ for its discriminant and $\Omega_E^+$ for the least positive real period of its N\'{e}ron differential. Let $L(E, s)$ be the complex $L$-series of $E$. Define $\Omega_E=\delta_E\Omega_E^+$, where $\delta_E=1$ or $2$ is the number of connected components of $E(\BR)$. Let $c_\ell(E)$ be the Tamagawa number of $E$ at each finite prime $\ell$. Let $\Sha(E)$ denote the Tate--Shafarevich group of $E$.

If $L(E,1)\ne 0$, modularity and the celebrated results of Gross--Zagier \cite{Gross} and Kolyvagin \cite{Kolyvagin} show that both $E(\BQ)$ and $\Sha(E)$ are finite. See also Coates--Wiles \cite{CW} in the case of complex multiplication. Moreover, the Birch--Swinnerton-Dyer conjecture predicts that
\begin{equation}\label{bsd}
L(E,1)=\frac{|\Sha(E)|\ \Omega_E \prod_\ell c_\ell (E)}{|E(\BQ)_\mathrm{tor}|^2}.
\end{equation}

\begin{hyp}\label{hyp:bsd}
Let $E$ be any elliptic curve defined over $\BQ$ with $L(E,1)\ne0$. The Birch--Swinnerton-Dyer formula \eqref{bsd} is true, and $|\Sha(E)|\ll_\varepsilon N_E^{1/2+\varepsilon}$ for any $\varepsilon>0$, where the implied constant depends only on $\varepsilon$.
\end{hyp}

The second assertion is the rank zero case of the Goldfeld--Szpiro conjecture \cite{GS}. Under Hypothesis \ref{hyp:bsd} and the Riemann hypothesis for the relevant weight-$3/2$ Rankin--Selberg zeta functions, the argument of Goldfeld--Szpiro \cite[Theorem 2]{GS} yields the Szpiro bound $|\Delta_E|\ll_\varepsilon N_E^{6+\varepsilon}$. Applying this bound to the curves $2$-isogenous to the Frey curve 
$$E:\ y^2=x(x-a)(x+b)$$ 
as in \cite[\S{} I.3]{Estelle}, they obtain the weak $abc$ inequality $c\ll_\varepsilon R^{6/5+\varepsilon}$. Later, in a survey article, Goldfeld \cite[\S{} 4]{Goldfeld} recorded under the same assumptions another weak $abc$ inequality $(abc)^{1/3}\ll_\varepsilon R^{1+\varepsilon}$.

Vojta's conjectures on heights of algebraic points imply the $abc$ conjecture \cite{Vojta}. See also \cite[\S{} I.5]{Estelle}. Murty \cite[Theorem 1]{Murty} studied an equivalence between an $abc$-type bound and a modular degree conjecture for Frey--Hellegouarch curves. For the relation between Shimura curves and the $abc$ conjecture, see Pasten \cite{Pasten}.

For a nonzero squarefree integer $d$, let $E^{(d)}$ be its quadratic twist by $d$. We shall apply \eqref{bsd} to one twist of each Frey curve. Hoffstein--Kontorovich \cite[\S{} 1.3]{HK} proposed a Lindel\"of-type bound for multiple Dirichlet series associated with quadratic twists. Their paper studies the first nonvanishing twist, that is, the least $|d|$ for which $L(E^{(d)},1)\ne0$. However, we need a lower bound for this value in terms of $N_E$.

Write $N=N_E$ if there is no danger of confusion. For the automorphic representation $\pi_E$ attached to $E$, we make the unitary normalisation $L(s,\pi_E)=L(E,s+1/2)$. Put $S=\{2\}\cup\{p:p\mid N\}$. Write $L^S$ for the Euler product with the factors at $S$ omitted. We write $\chi_d$ for the primitive quadratic character of discriminant $d$ or $4d$ according as $d\equiv1\mod 4$ or not, with $\chi_1=1$.

For $\Re s$ and $\Re w$ sufficiently large, we define our double zeta series by
\begin{equation}\label{eq:weyl-double-zeta}
 \mathcal Z_E(s,w)
 =\frac12
 \sum_{\substack{d\ne0\ \text{squarefree},\ m\ge1\\(dm,2N)=1}}
\frac{L^S(s,\pi_E\otimes\chi_d)P_{d,m}(s)}
 {(|d|m^2)^w}.
\end{equation}
Here $s$ parametrizes the $L$-function, and the Dirichlet series in $w$ is indexed by $|d|m^2$. Both signs are averaged, and no condition $(d,m)=1$ is imposed. The product $P_{d,m}(s)$ is defined later in \eqref{P}. We prove meromorphic continuation of  $\mathcal Z_E(s,w)$ in Lemma \ref{continuation}. We formulate a Lindel\"of-type bound of  $\mathcal Z_E(s,w)$ in the conductor aspect. For our purpose, the conductor aspect is crucial, whereas in the $t$-aspect any fixed polynomial bound suffices.

\begin{hyp}[Lindel\"of-type bound]\label{hyp:hk}
For every $\varepsilon>0$, there are constants $C_\varepsilon>0$ and $A_\varepsilon\ge0$, independent of $E$, such that
\begin{equation}\label{eq:weyl-uniform-bound}
 |\mathcal Z_E(\frac{1}{2},\frac{1}{2}+it)|
 \le C_\varepsilon N^\varepsilon(1+|t|)^{A_\varepsilon}
\quad (t\in\mathbb R).
\end{equation}
\end{hyp}

We combine this estimate with the projection method, the Birch--Swinnerton-Dyer formula and the Goldfeld--Szpiro bound to get the following main result of this paper.

\begin{thm}\label{thm:abc}
Hypotheses \ref{hyp:bsd} and \ref{hyp:hk} imply the $abc$ conjecture.
\end{thm}

\section{The projection method and multiple Dirichlet series}\label{sec:weyl}

In the projection method the arithmetic conditions suggest the choice of a finite abelian group. The next question is how to include the resulting sums in a family of Dirichlet series closed under functional equations. For quadratic twists we project onto local square classes and use the symmetries of a Weyl group to construct the local factors. We derive two functional equations and use them to prove meromorphic continuation. We then formulate a Lindel\"of-type conjecture for the family.

\subsection{The Weyl group and the local factors}
Let $\alpha_1,\ldots,\alpha_r$ be a set of simple roots of a simply laced root system $\Phi$. Put $t_j=s_j-1/2$. Then the simple reflection $\sigma_i$ associated with $\alpha_i$ acts by
$$
 (\sigma_i t)_j=\begin{cases}
 -t_i,&j=i,\\
 t_j+t_i,&\text{if $\alpha_j$ is adjacent to $\alpha_i$},\\
 t_j,&\text{otherwise}.
 \end{cases}
$$
Chinta--Gunnells \cite[Theorem 3.4]{CG} define the action of $\sigma_i$ by taking even and odd parts in the neighbouring variables. They obtain the local factor by averaging over the Weyl group $W(\Phi)$.

For the local factors we take $\Phi=A_3$. Under the identification $W(A_3)\cong S_4$, the simple reflections $\sigma_1,\sigma_2,\sigma_3$ correspond to the pumutations $(12),(23),(34)$, respectively. If we write $x,y,z$ for the corresponding variables, Chinta--Gunnells \cite[Example 3.7]{CG} give
\begin{equation}\label{local}
 F_p(x,y,z)=
 \frac{1-xy-yz+xyz+pxy^2z-px^2y^2z-pxy^2z^2+px^2y^3z^2}
 {(1-x)(1-y)(1-z)(1-px^2y^2)(1-py^2z^2)(1-p^2x^2y^2z^2)}.
\end{equation}
For each prime $p\notin S$, let $\alpha,\beta$ be the Satake parameters of $\pi_E$ at $p$, so that $\alpha\beta=1$ and $|\alpha|=|\beta|=1$. Write $\lambda=\alpha+\beta$ and $\gamma=\chi_d(p)$.
To obtain the Euler factor of the twist, we take $f_\nu(y)=F_p(\nu\alpha p^{-s},y,\nu\beta p^{-s})$. Indeed, if $p\nmid d$, we have
$$
 f_\gamma(0)=\frac1{(1-\gamma\alpha p^{-s})(1-\gamma\beta p^{-s})}
 =L_p(s,\pi_E\otimes\chi_d).
$$
Recall that $d$ is squarefree. Thus the exponent of $p$ in $|d|m^2$ is even or odd according as $p\nmid d$ or $p\mid d$. Putting $v=y^2$, we accordingly define the polynomials $P_{p,j}(s;\gamma)$ by
$$
 \sum_{j\ge0}P_{p,j}(s;\gamma)v^j=
 \begin{cases}
 \dfrac{f_\gamma(y)+f_\gamma(-y)}{2f_\gamma(0)},&p\nmid d,\\[5pt]
 \dfrac{f_1(y)-f_1(-y)}{2y},&p\mid d.
 \end{cases}
$$
In either case, on writing $u=p^{1/2-s}$, we obtain from \eqref{local} that
\begin{equation}\label{P}
 \sum_{j\ge0}P_{p,j}(s;\gamma)v^j
 =\frac{(1+u^2v)(1+\gamma^2u^2v/p)-\gamma\lambda u(1+u^2)v/\sqrt p}
 {(1-v)(1-\alpha^2u^2v)(1-\beta^2u^2v)(1-u^4v)}.
\end{equation}
For any positive integer $m$ with $(dm,2N)=1$, we now put
$$
 P_{d,m}(s)=\prod_{p^j\Vert m}P_{p,j}(s;\chi_d(p)),
$$
where the empty product for $m=1$ is taken to be $1$. Note that we take $\gamma=0$ in \eqref{P} when $p$ divides both $d$ and $m$. The substitution $(u,v)\mapsto(u^{-1},u^4v)$ leaves the right hand side of \eqref{P} unchanged. Comparing coefficients of $v^j$, we obtain
\begin{equation}\label{PFE}
 P_{d,m}(s)=m^{2(1-2s)}P_{d,m}(1-s).
\end{equation}
This explains our choice of the denominator in \eqref{eq:weyl-double-zeta}. The functional equation of the twist contributes $|d|^{1-2s}$. Multiplying by $m^{2(1-2s)}$ in \eqref{PFE}, we obtain $(|d|m^2)^{1-2s}$.

In $F_p(\alpha p^{-s},p^{-w},\beta p^{-s})$ the two outer variables have the same exponent $s$, though $\alpha$ and $\beta$ may differ. The plane $s_1=s_3$ is preserved by $\sigma_1\sigma_3$ and $\sigma_2$, but by neither $\sigma_1$ nor $\sigma_3$ separately. Writing $(s_1,s_2,s_3)=(s,w,s)$, we obtain the respective transformations
\begin{equation}\label{reflections}
 a(s,w)=(1-s,w+2s-1),\quad b(s,w)=(s+w-1/2,1-w).
\end{equation}
Put $v=2s+w-1$. In the coordinates $(v-1/2,w-1/2)$, $a$ interchanges the coordinates and $b$ changes the sign of the second. Hence they generate all eight signed permutations, giving $W(C_2)$. Since $(12)(34)$ and $(23)$ are involutions whose product is a $4$-cycle, they generate a dihedral subgroup of order eight in $W(A_3)$. Its action on the plane is therefore faithful. This is the folding of $A_3$ to $C_2$ (see \cite[\S{} 3.1]{Dunn}).

\subsection{The projection method}
Let $G$ be any finite abelian group, and write $\widehat G$ for its character group. Recall that, for any $g,C\in G$, we have
\begin{equation}\label{proj}
 {\bf1}_{g=C}=\frac{1}{|G|}\sum_{\psi\in\widehat G}\overline{\psi(C)}\psi(g).
\end{equation}
For the Goldbach conjecture, two of the present authors \cite{LiLiuGoldbach} take $G=(\BZ/N\BZ)^\times$, where $N>2$ is the even integer in question. If $N/3\le n,m\le2N/3$ and $(nm,N)=1$, on taking the odd characters modulo $N$ we obtain from \eqref{proj} that 
$$
 \frac{2}{\varphi(N)}\sum_{\substack{\psi\ {\rm mod}\ N\\\psi(-1)=-1}}
 \psi(n)\overline{\psi(m)}={\bf1}_{n=m}-{\bf1}_{n+m=N}.
$$
Thus only one modulus occurs in the projection. To estimate the resulting correlations between primes, they consider functions of several complex variables.

In our case, we wish to consider together those twists of $E$ for which $d$ lies in a given square class at each prime in $S$. We therefore take
$$
 G_S=(\BZ/8\BZ)^\times\times\prod_{\substack{p\mid N\\p>2}}\BF_p^\times/(\BF_p^\times)^2,
$$
where $N=N_E$ is as before, which should not be confused with the $N$ in the last paragraph. For any integer $d$ prime to $2N$, we write $[d]$ for its image in $G_S$. Thus $[d]$ determines precisely these local square classes.

Writing $d=\sigma n_0$, where $\sigma=\pm1$ and $n_0>0$, we define, for each $\psi\in\widehat G_S$, we have 
\begin{equation}\label{Zprojection}
 Z_E^\sigma(s,w;\psi)=
 \sum_{\substack{n_0\ge1\ \text{squarefree},\ m\ge1\\(n_0m,2N)=1}}
 \frac{L^S(s,\pi_E\otimes\chi_{\sigma n_0})P_{\sigma n_0,m}(s)\psi(n_0)}
 {(n_0m^2)^w}.
\end{equation}
Note that $\psi(n_0m^2)=\psi(n_0)=\psi([n_0])$, since $\psi^2=1$. In particular, by \eqref{eq:weyl-double-zeta} we have
\begin{equation}\label{Zscalar}
 \mathcal Z_E(s,w)=\frac12\sum_{\sigma=\pm1}Z_E^\sigma(s,w;1).
\end{equation}
In the notation of Hoffstein--Kontorovich \cite[(3.1)]{HK}, with the correction polynomials \eqref{P}, we have $$Z_E^\sigma(s,w;1)=Z^S(s,w;1,\chi_\sigma;\pi_E).$$

For each $C\in G_S$, let $Z_{\sigma,C}(s,w)$ denote the part of $Z_E^\sigma(s,w;1)$ for which $[n_0]=C$. It follows from \eqref{proj} that
\begin{equation}\label{class}
 Z_{\sigma,C}(s,w)=\frac{1}{|G_S|}\sum_{\psi\in\widehat G_S}
 \overline{\psi(C)}Z_E^\sigma(s,w;\psi).
\end{equation}
Thus a uniform bound in $\psi$ for \eqref{Zprojection} also holds for each series in \eqref{class}. We shall use this projection to calculate the residue at $w=1$.

\subsection{The two functional equations and meromorphic continuation}
We derive the two functional equations by summing in two different orders, as in \cite[\S\S{} 4.1--4.4]{DGH} and \cite[\S\S{} 3.1--3.2]{HK}. As we make no assumption on the conductor $N$ of $E$, we give the details at the primes in $S$. For newforms of odd cubefree level which are minimal under twisting, see \cite[Lemmas 3.5 and 3.6]{Dunn}.

For integers prime to $2N$, each character of $G_S$ agrees with a Dirichlet character modulo $8\prod_{p\mid N,\ p>2}p$. In forming conductors, root numbers and Euler factors we always take the primitive character inducing a given product. In particular, we form the product before taking its conductor.

For $\psi,\xi\in\widehat G_S$, put
$$
 Z(s,w;\psi,\xi)=\sum_{\substack{n,r\ge1\\(nr,2N)=1}}
 \frac{H(n,r)\xi(n)\psi(r)}{n^sr^w},
$$
where $H(1,1)=1$ and, for each $p\notin S$, we define $H(p^k,p^l)$ by
$$
 T_p(X,Y)=F_p(\alpha X,Y,\beta X)
 =\sum_{k,l\ge0}H(p^k,p^l)X^kY^l.
$$
When $(nr,n'r')=1$, we put
$$
 H(nn',rr')=H(n,r)H(n',r')
 \bigg(\frac r{n'}\bigg)\bigg(\frac {r'}n\bigg),
$$
where the symbols on the right are Jacobi symbols. The rule is consistent by multiplicativity in each argument. For fixed $r$ the product of all the symbols is
$$
 \prod_{p^k\Vert n}\bigg(\frac{r/p^{v_p(r)}}p\bigg)^k
 =\prod_{p^l\Vert r}\bigg(\frac p{n/p^{v_p(n)}}\bigg)^l.
$$
These are the same factors grouped first by the primes of $n$ and then by those of $r$. By \eqref{local}, $T_p(X,Y)$ is uniformly bounded on $|X|=|Y|=p^{-1}$. Cauchy's estimate gives $H(n,r)\ll_\varepsilon(nr)^{1+\varepsilon}$, so the series converges absolutely for $\Re s,\Re w>2$.

We first sum over $n$. Write $r=n_0m^2$ with $n_0$ squarefree, and put
$$
 P^\xi_{n_0,m}(s)=\prod_{p^j\Vert m}P_{p,j}(s;\xi(p)\chi_{n_0}(p)).
$$
Fix $p\notin S$ and put $l=v_p(r)$. In $[Y^l]T_p(X,Y)$, we take $X=\xi(p)(\frac{r/p^l}{p})p^{-s}$. For even $l$ the sign is $\xi(p)\chi_{n_0}(p)$. For odd $l$ this coefficient is even in $X$ by \eqref{local}, and the local $L$-factor is $1$. We then take $\gamma=0$ in \eqref{P}, even if $p\mid m$. Hence
\begin{equation}\label{interchange0}
 Z(s,w;\psi,\xi)=
 \sum_{\substack{n_0\ge1\ \text{squarefree},\ m\ge1\\(n_0m,2N)=1}}
 \frac{\psi(n_0)L^S(s,\pi_E\otimes\xi\chi_{n_0})P^\xi_{n_0,m}(s)}
 {(n_0m^2)^w}.
\end{equation}
In particular, $Z_E^\sigma(s,w;\psi)=Z(s,w;\psi,\chi_\sigma)$. Note that \eqref{PFE} holds also for $P^\xi_{n_0,m}$.

We now sum over $r$ first. Writing $n=n_0n_1^2$ with $n_0$ squarefree, we obtain
\begin{equation}\label{interchange}
 Z(s,w;\psi,\xi)=\sum_{\substack{n\ge1\\(n,2N)=1}}
 \frac{\xi(n)L^S(w,\psi\widetilde\chi_{n_0})U_n(w;\psi)}{n^s},
\end{equation}
where $\widetilde\chi_{n_0}(r)=(\frac r{n_0})$. To see this, we write $[X^k]$ for the coefficient of $X^k$ and put
$$
 U_{p,2j}(Y)=[X^{2j}](1-Y)T_p(X,Y),\quad U_{p,2j+1}(Y)=[X^{2j+1}]T_p(X,Y).
$$
Put $u=X^2$, $v=pX^2Y^2$, $z=X^2Y$ and
$$
 D_p(u,v)=(1-puv)(1-\alpha^2u)(1-\beta^2u)(1-\alpha^2v)(1-\beta^2v).
$$
Separating the even and odd powers of $X$ in \eqref{local}, we find that
$$
 \begin{aligned}
 \sum_{j\ge0}U_{p,2j}(Y)X^{2j}
 &=\frac{(1+u)(1+v)(1+z)-\lambda^2z(1+pz)}{D_p(u,v)},\\
 \sum_{j\ge0}U_{p,2j+1}(Y)X^{2j}
 &=\frac{\lambda(1-uv)}{D_p(u,v)}.
 \end{aligned}
$$
In particular, these coefficients are polynomials in $Y$, and $U_{p,2j+1}(Y)$ is even. For $p^k\Vert n$, put $e_p=\psi(p)(\frac p{n/p^k})$. Then
$$
 U_n(w;\psi)=\prod_{p^k\Vert n}U_{p,k}(e_p p^{-w}).
$$
Indeed, for $k=v_p(n)$ even, the local Dirichlet factor is $(1-\psi(p)\widetilde\chi_{n_0}(p)p^{-w})^{-1}$. When $k>0$ is even, $\psi(p)\widetilde\chi_{n_0}(p)=e_p$. For odd $k$ the factor is $1$ and the sign of $e_p$ is immaterial. This proves \eqref{interchange}.

The substitution $(X,Y)\mapsto(\sqrt p\,YX,1/(pY))$ interchanges $u,v$ and fixes $z$. Both generating functions are therefore invariant. Comparing coefficients, we obtain
$$
 U_{p,k}(Y)=(pY^2)^{\lfloor k/2\rfloor}U_{p,k}(1/(pY)).
$$
Since $e_p=\pm1$, we have $1/(p\,e_p p^{-w})=e_p p^{-(1-w)}$. On multiplying over $p^k\Vert n$, we obtain
\begin{equation}\label{functionUn}
 U_n(w;\psi)=n_1^{1-2w}U_n(1-w;\psi).
\end{equation}
With this, we can prove the following lemma.
\begin{lem}\label{continuation}
Let $v=2s+w-1$ and put $D(s,w)=w(1-w)v(1-v)$. For every elliptic curve $E$ over $\BQ$ and every $\psi,\xi\in\widehat G_S$, the function $D(s,w)Z(s,w;\psi,\xi)$ extends to an entire function on $\BC^2$. For fixed $E$, it has polynomial growth in $|\Im s|+|\Im w|$ when $\Re s$ and $\Re w$ lie in bounded intervals.
\end{lem}

\begin{proof}
In either expansion \eqref{interchange0} or \eqref{interchange}, fix $C=[n_0]\in G_S$ and put
$$
 \delta=\bigg(\frac{-1}{n_0}\bigg),\quad d_0=\delta n_0.
$$
Then $d_0\equiv1\mod 4$, so $\chi_{d_0}$ has conductor $n_0$. By quadratic reciprocity,
$$
 \widetilde\chi_{n_0}=\chi_{d_0},\quad \chi_{n_0}=\chi_\delta\chi_{d_0}.
$$
For $p\in S$ we have
$$
 \chi_{d_0}(p)=
 \begin{cases}
  (\frac{\delta n_0}{p}),&p>2,\\
  (-1)^{(n_0^2-1)/8},&p=2.
 \end{cases}
$$
Thus $C$ determines $\delta$ and all these values.

In the first expansion \eqref{interchange0}, let $F$ be the twist of $E$ by the primitive character inducing $\xi\chi_\delta$, and put $Q=N_F$. For fixed $\xi$ this curve depends only on the component of $C$ modulo $8$. It has good reduction outside $S$, whence $(d_0,2Q)=1$. We have
$$
 \pi_E\otimes\xi\chi_{n_0}=\pi_F\otimes\chi_{d_0}.
$$
The formula for twists of coprime conductor \cite[\S{} 1]{RadSound}, applied to $F$, gives
$$
 \operatorname{cond}(\pi_E\otimes\xi\chi_{n_0})=Qn_0^2,\quad \epsilon(\pi_E\otimes\xi\chi_{n_0})=\epsilon(F)\chi_{d_0}(-Q).
$$
Here $\chi_{d_0}(-Q)=\delta\prod_{p\in S}\chi_{d_0}(p)^{v_p(Q)}$. If $L_p(s,\pi_F)=\prod_j(1-\alpha_{p,j}p^{-s})^{-1}$, then for $p\in S$,
$$
 L_p(s,\pi_F\otimes\chi_{d_0})=\prod_j(1-\alpha_{p,j}\chi_{d_0}(p)p^{-s})^{-1}.
$$
This follows since $\chi_{d_0}$ is unramified at $p$. In particular, even if twisting by $\xi\chi_\delta$ lowers the conductor or restores a missing Euler factor, we use the conductor and the Euler factors of $F$. This applies also at $2$.

For any elliptic curve $F$ over $\BQ$ we have $v_p(N_F)\le2+3v_p(3)+6v_p(2)$ by \cite[Theorem IV.10.4]{Silverman}. Since the present $F$ has good reduction outside $S$, we have
$$
 Q\ll \prod_{\substack{p\mid N\\p>2}}p^2\le N^2.
$$

In the second expansion \eqref{interchange}, let $Q'=\operatorname{cond}(\psi)\le8N$. Since $(Q',n_0)=1$, the primitive character $\psi\chi_{d_0}$ has conductor $Q'n_0$, root number $1$ and parity $\psi(-1)\delta$. At $p\in S$ its Euler factor is $1$ if $p\mid Q'$ and $(1-\psi(p)\chi_{d_0}(p)p^{-w})^{-1}$ otherwise. Here $\psi(p)$ denotes the value of the primitive character.

Let $B_{\xi,C}(s)$ and $A_{\psi,C}(w)$ denote, in the first and second cases respectively, the factor
$$
 \epsilon Q_0^{1/2-z}\frac{L_\infty(1-z)}{L_\infty(z)}
 \prod_{p\in S}\frac{L_p(1-z)}{L_p(z)},
$$
where $(z,Q_0)=(s,Q)$ or $(w,Q')$, and $\epsilon$ and $L_p$ are the root number and the local factors of the corresponding primitive $L$-function. We may take the factors at infinity to be
$$
 (2\pi)^{-s}\Gamma(s+1/2),\quad \pi^{-w/2}\Gamma((w+\kappa)/2),
$$
where $(-1)^\kappa=\psi(-1)\delta$ and $\kappa=0$ or $1$. All inverse roots of the Euler polynomials have modulus at most one. In particular $L_p(1-z)$ has no pole for $\Re z<1$. Thus $B_{\xi,C}(z)$ and $A_{\psi,C}(z)$ are holomorphic for $\Re z<1$. Stirling's formula gives polynomial growth on closed vertical strips there.

We next specify the regions in which we may apply the functional equations term by term. Fix $A>3$. For $|\Re s|<A$ and $|\Re w|<A$, respectively, we have
$$
 |P^\xi_{n_0,m}(s)|\ll_{A,\varepsilon}m^{4A+3+\varepsilon},\quad |U_n(w;\psi)|\ll_{A,\varepsilon}n^{A+1+\varepsilon}.
$$
For the first bound, we apply Cauchy's estimate to \eqref{P} on the circle $|v|=p^{-4A-3}$. For the second bound, we see from \eqref{local} that both $T_p(X,Y)$ and $(1-Y)T_p(X,Y)$ are uniformly bounded for $|X|=p^{-A-1}$ and $|Y|=p^A$. By Cauchy's estimate in $X$, we have
$$
 |U_{p,k}(Y)|\ll p^{(A+1)k}\quad (|Y|=p^A).
$$
Since $U_{p,k}(Y)$ is a polynomial in $Y$, the same estimate holds for $|Y|\le p^A$ by the maximum modulus principle. Taking $Y=e_pp^{-w}$ and multiplying over $p^k\Vert n$, we obtain the second bound.

The functional equations and convexity for the individual $L$-functions give, for some $c_A>0$,
$$
 \begin{aligned}
 L^S(s,\pi_F\otimes\chi_{d_0})&\ll_{A,E}(n_0(1+|\Im s|))^{c_A}&&(|\Re s|<A),\\
 (w-1)L^S(w,\psi\chi_{d_0})&\ll_{A,E}(n_0(1+|\Im w|))^{c_A}&&(|\Re w|<A).
 \end{aligned}
$$
The factor $w-1$ removes the only possible pole, which occurs for $\psi=1$ and $n_0=1$. Take $B>2A+c_A+5$. The first expansion and the second multiplied by $w-1$ converge normally in the respective tubes
$$
 T_a=\{|\Re s|<A,\ \Re w>B\},\quad T_b=\{|\Re w|<A,\ \Re s>B\}.
$$
Up to powers of the imaginary parts, the majorants are $n_0^{c_A-B}m^{4A+4-2B}$ and $n^{A+2+c_A-B}$, respectively. Thus $D(s,w)Z(s,w;\psi,\xi)$ has polynomial growth over compact subsets of either real base.

Both $L$-functions are self-dual. On omitting the Euler factors at $S$, their functional equations give
$$
 \begin{aligned}
 L^S(s,\pi_E\otimes\xi\chi_{n_0})
 &=B_{\xi,C}(s)n_0^{1-2s}L^S(1-s,\pi_E\otimes\xi\chi_{n_0}),\\
 L^S(w,\psi\widetilde\chi_{n_0})
 &=A_{\psi,C}(w)n_0^{1/2-w}L^S(1-w,\psi\widetilde\chi_{n_0}).
 \end{aligned}
$$
Combining these powers with those in \eqref{PFE} and in the functional equation \eqref{functionUn} for $U_n$, we obtain
$$
n_0^{1/2-w}n_1^{1-2w}=n^{1/2-w}.
$$
Write $\boldsymbol Z=(Z(s,w;\psi,\xi))_{\psi,\xi}$. Since $[r]=[n_0]$ in the first expansion and $[n]=[n_0]$ in the second, projection by \eqref{proj} gives
$$
 \boldsymbol Z(s,w)=M_a(s)\boldsymbol Z(a(s,w)), \quad \boldsymbol Z(s,w)=M_b(w)\boldsymbol Z(b(s,w)).
$$
More explicitly, for any vector $\boldsymbol u=(u_{\psi,\xi})_{\psi,\xi}$, we have
$$
 \begin{aligned}
 (M_a(s)\boldsymbol u)_{\psi,\xi}
 &=\frac1{|G_S|}\sum_{C\in G_S}\sum_{\lambda\in\widehat G_S}
 B_{\xi,C}(s)\overline{\lambda(C)}u_{\psi\lambda,\xi},\\
 (M_b(w)\boldsymbol u)_{\psi,\xi}
 &=\frac1{|G_S|}\sum_{C\in G_S}\sum_{\lambda\in\widehat G_S}
 A_{\psi,C}(w)\overline{\lambda(C)}u_{\psi,\xi\lambda}.
 \end{aligned}
$$
The first identity holds initially on $V_a=\{|\Re s-1/2|<1/8,\ \Re w>B+1\}$, since $V_a$ and $aV_a$ lie in $T_a$. Similarly, for $V_b=\{|\Re w-1/2|<1/8,\ \Re s>B+1\}$ we have $V_b,bV_b\subset T_b$.

Put $\boldsymbol H=D\boldsymbol Z$, where $D=D(s,w)$. Each of $T_a,T_b$ meets the tube $T_0=\{\Re s>2,\ \ \Re w>2\}$ of absolute convergence, where the two expansions agree. Thus $\boldsymbol H$ is holomorphic on the connected tube $T_0\cup T_a\cup T_b$. By Bochner's tube theorem \cite[Proposition 4.6]{DGH} it extends to the convex hull $U$ of this union.

The map $a$ interchanges $v,w$, while $b$ fixes $v$ and replaces $w$ by $1-w$. Thus $D\circ a=D\circ b=D$ and the same functional equations hold for $\boldsymbol H$ on $V_a,V_b$.

Let $g=a$ or $b$, with $z_a=s$ and $z_b=w$. Since $g^2=1$ and $M_g(z_g)$ is holomorphic for $\Re z_g<1$, the function $M_g(z_g)\boldsymbol H(g(s,w))$ is holomorphic on
$$
 gU\cap\{\Re z_g<3/4\}.
$$
Its intersection with $U$ is convex and contains $V_g$. On $V_g$ this function agrees with $\boldsymbol H$ by the corresponding functional equation. Hence they agree throughout the intersection. We apply Bochner's theorem to the union and replace $U$ by its convex hull. At every step the enlarged tube still contains $V_g$ and $gV_g$ for both choices of $g$.

We carry this out successively for $a,b,a,b$. Put $(x,y)=(\Re s-1/2,\Re w-1/2)$. For $x,y$ sufficiently large and positive the successive images are
$$
 \begin{aligned}
 (x,y)&\xrightarrow{a}(-x,y+2x)\xrightarrow{b}(x+y,-y-2x)\\
 &\xrightarrow{a}(-x-y,y)\xrightarrow{b}(-x,-y).
 \end{aligned}
$$
At each step the coordinate to which the half-plane condition applies is negative in the shifted coordinates. The convex hull of the original quadrant and its negative is the whole plane. Thus $\boldsymbol H$ is entire. By the identity theorem the two functional equations for $\boldsymbol Z$ now hold meromorphically on $\BC^2$.

By the matrix bounds, each reflection preserves polynomial growth over compact subsets of the real base. A finite covering gives the same conclusion on the union. It remains to check the growth on taking convex hulls. Let $V$ be a connected open set relatively compact in the real base.

For each component $H$ of $\boldsymbol H$ take positive integers $K,B$ so large that $K+s$ and $K+w$ have no zeros over $\operatorname{conv}V$ and the quotient below is bounded on $V+i\BR^2$. Put
$$
 f(s,w)=\frac{H(s,w)}{(K+s)^B(K+w)^B}.
$$
Write $M=\sup_{V+i\BR^2}|f|$. For any $\lambda$ with $|\lambda|>M$, Bochner's theorem gives the analytic continuation of both $f$ and $(f-\lambda)^{-1}$ to $\operatorname{conv}V+i\BR^2$. It follows that $f$ cannot take the value $\lambda$ there, and so $|f|\le M$ on this larger tube. Exhausting the connected base by such $V$, we see that each compact subset of its convex hull lies in some $\operatorname{conv}V$. Clearing the denominator on that tube gives the asserted polynomial bound.
\end{proof}

\subsection{A Lindel\"of-type conjecture}
For the $abc$ conjecture we need to know how the bound varies with the conductor of $E$. In view of the Lindel\"of principle of Hoffstein--Kontorovich \cite[\S{} 1.3]{HK}, we make the following conjecture for the series \eqref{Zprojection}.

\begin{conj}\label{conj:projection}
For any $\varepsilon>0$, there exist constants $C_\varepsilon>0$ and $A_\varepsilon\ge0$, depending only on $\varepsilon$, such that for all $E$, both signs $\sigma$ and all $\psi\in\widehat G_S$ we have
\begin{equation}\label{Lindelof}
 |Z_E^\sigma(\tfrac12,\tfrac12+it;\psi)|
 \le C_\varepsilon N^\varepsilon(1+|t|)^{A_\varepsilon}
 \ \ (t\in\BR).
\end{equation}
\end{conj}

We immediately have the following result from \eqref{Zscalar} on taking $\psi=1$ in \eqref{Lindelof} and averaging over the two signs of $\sigma$. For Theorem \ref{thm:abc}, we need only the average over the two signs with $\psi=1$. 

\begin{prop}\label{weak}
Conjecture \ref{conj:projection} implies Hypothesis \ref{hyp:hk} with the same constants.
\end{prop}

\section{Quadratic twists of elliptic curves}\label{sec:twists}

For our application to the $abc$ conjecture we need to find, for each Frey curve, a single quadratic twist with a small twisting parameter and a sufficiently large central $L$-value. Under Hypothesis \ref{hyp:hk} we can do it for every elliptic curve over $\BQ$.

\begin{thm}\label{thm:twist}
Assume Hypothesis \ref{hyp:hk}. Let $E$ be an elliptic curve over $\BQ$ of conductor $N$. Then for any $\eta>0$ there exists a nonzero squarefree integer $d=d(E,\eta)$ with $(d,2N)=1$ such that
\begin{equation}\label{smalltwist}
 |d|\ll_\eta N^\eta,\ \ L(E^{(d)},1)\gg_\eta N^{-\eta}.
\end{equation}
Here the implied constants depend only on $\eta$.
\end{thm}

We prove Theorem \ref{thm:twist} by estimating a first moment of the central $L$-values. In Section \ref{sec:abc}, we shall apply Hypothesis \ref{hyp:bsd} to the twist so obtained for the Frey curve.

\subsection{The weights in the first moment}
We begin by expressing the local factors $P_{p,j}(1/2;\gamma)$ as sums of squares. This will allow us to pass from a lower bound for the first moment to a lower bound for a single central value.
For each prime $p\notin S$, let $\alpha_p,\beta_p$ be the Satake parameters of $\pi_E$ at $p$. Put $\lambda_{p,-1}=0$ and, for $j\ge0$, let
$$
 \lambda_{p,j}=\sum_{i=0}^j\alpha_p^{j-i}\beta_p^i.
$$

\begin{lem}\label{positive}
Let $d,m$ be as in \eqref{eq:weyl-double-zeta}. Then we have
\begin{equation}\label{Pbound}
 1\le P_{d,m}(\tfrac12)\le\tau(m)^5,
\end{equation}
where $\tau(m)$ is the number of positive divisors of $m$.
\end{lem}
\begin{proof}
Fix a prime $p\notin S$. For simplicity, we omit the suffix $p$ from $\alpha_p,\beta_p,\lambda_{p,r}$ and allow $\gamma$ to be any of $0,1,-1$. Writing $D_p(v)=(1-v)(1-\alpha^2v)(1-\beta^2v)$,  by the Hecke relation, we have
$$
 \sum_{r\ge0}\lambda_r^2v^r=\frac{1+v}{D_p(v)},\quad \sum_{r\ge0}\lambda_r\lambda_{r-1}v^r=\frac{(\alpha+\beta)v}{D_p(v)}.
$$
Putting $u=1$ in \eqref{P} and using these identities, we obtain
\begin{equation}\label{squares}
 P_{p,j}(\tfrac12;\gamma)
 =\sum_{r=0}^j\bigg(\lambda_r-\frac{\gamma}{\sqrt p}\lambda_{r-1}\bigg)^2.
\end{equation}
Now $\lambda_0=1$, and all the $\lambda_r$ are real with $|\lambda_r|\le r+1$. Thus, for $j\ge1$,
$$
 1\le P_{p,j}(\tfrac12;\gamma)\le\sum_{r=0}^j(2r+1)^2\le4(j+1)^3\le(j+1)^5.
$$
Taking $\gamma=\chi_d(p)$ and multiplying over $p^j\Vert m$ proves the lemma, also when $(d,m)>1$.
\end{proof}

Write $\ell_d=L^S(1/2,\pi_E\otimes\chi_d)$ and $P_{d,m}=P_{d,m}(1/2)$. A star indicates that $d,m$ run over the same set as in \eqref{eq:weyl-double-zeta}. Fix a non-negative $h\in C_c^\infty((1,2))$ with $\int_0^\infty h(y)\,dy=1$. For $X>0$ put
\begin{equation}\label{weights}
 a_{d,m}(X)=\frac12 P_{d,m}h\bigg(\frac{|d|m^2}X\bigg),\quad M(X)=\sum_{d,m}^*a_{d,m}(X)\ell_d.
\end{equation}
By \eqref{Pbound} these weights are non-negative. For fixed $m$ the support of $h$ gives $0<|d|<2X/m^2$, so
\begin{equation}\label{Wbound}
 \sum_{d,m}^*a_{d,m}(X)\le 2\|h\|_\infty X\sum_{m\ge1}\frac{\tau(m)^5}{m^2}\ll_h X.
\end{equation}
Since the weights are non-negative and the $\ell_d$ are real, then \eqref{Wbound} gives
\begin{equation}\label{maximum}
 \max_{a_{d,m}(X)>0}\ell_d\gg_h\frac{M(X)}X.
\end{equation}

\subsection{The residue at \texorpdfstring{$w=1$}{w=1}}\label{sec:residue}
The main term of $M(X)$ comes from the pole of $\mathcal Z_E(1/2,w)$ at $w=1$. We shall use $K^{|S|}\ll_{K,\nu}N^\nu$ for $K\ge1$ and $\nu>0$, since $\prod_{p\in S}p\le2N$ and $K\le p^\nu$ for all sufficiently large $p$.

\begin{lem}\label{residue}
Let $E$ be any elliptic curve defined over $\BQ$. Then $\mathcal Z_E(1/2,w)$ is holomorphic in $\Re w>0$ apart from a simple pole at $w=1$, and, for fixed $E$, is of polynomial growth in closed vertical strips away from this pole. Moreover, for any $\delta>0$, we have
\begin{equation}\label{kappa}
 \kappa_E=\Res_{w=1}\mathcal Z_E(\tfrac12,w)
 =\bigg(\prod_{p\in S}(1-p^{-1})\bigg)L^S(1,\Sym^2\pi_E)\gg_\delta N^{-\delta}.
\end{equation}
\end{lem}

\begin{proof}
By \eqref{class} and Lemma \ref{continuation}, $D(s,w)Z_{\sigma,C}(s,w)$ is entire. Near $(1/2,1)$ only $w=1$ and $2s+w=2$ can give poles, each of order at most one. We calculate both residues before setting $s=1/2$.

Write
$$
 A_E(s)=\bigg(\prod_{p\in S}(1-p^{-1})\bigg)L^S(2s,\Sym^2\pi_E).
$$
For $\Re s$ sufficiently large the series \eqref{interchange}, multiplied by $w-1$, converges normally near $w=1$ by the proof of Lemma \ref{continuation}. We may thus take residues term by term. Only the principal character contributes, and
$$
 \psi\widetilde\chi_{n_0}\ \text{principal}\ \ \Longleftrightarrow\ \ \psi=1,\ \ n_0=1,
$$
since $(n_0,2N)=1$ and the conductor of $\psi$ is supported on $S$. The residue of $L^S(w,1)$ is $\prod_{p\in S}(1-p^{-1})$. Moreover $n=n_1^2$, so $\xi(n)=1$ and $e_p=1$ for $p\mid n$. Taking the even part of $T_p$ in $x$ gives
\begin{equation}\label{diagonal}
 \frac{1-p^{-1}}2\{T_p(x,p^{-1})+T_p(-x,p^{-1})\}
 =\frac{1}{(1-x^2)(1-\alpha^2x^2)(1-\beta^2x^2)}.
\end{equation}
Putting $x=p^{-s}$, we see that $\sum_{j\ge0}U_{p,2j}(p^{-1})p^{-2js}=L_p(2s,\Sym^2\pi_E)$. It follows from \eqref{interchange} and \eqref{class} that, for each $\sigma=\pm1$ and $C\in G_S$, we have
\begin{equation}\label{resclass}
 \Res_{w=1}Z_{\sigma,C}(s,w)=\frac{A_E(s)}{|G_S|}.
\end{equation}
This identity continues meromorphically in $s$. Indeed, for generic $s$ the left hand side is the restriction of $(w-1)Z_{\sigma,C}(s,w)$ to $w=1$, and Lemma \ref{continuation} gives its continuation.

For $\sigma=\pm1$ and $[n_0]=C$, let $\epsilon_{\sigma,C}$ be the root number of $E^{(\sigma n_0)}$, where $n_0>0$ is squarefree. Every $C$ occurs, since we may remove the square part of a positive representative. By the proof of Lemma \ref{continuation} the root number is independent of the choice of $n_0$. Applying \eqref{class} to the first functional equation in its proof and using character orthogonality, we obtain
$$
 Z_{\sigma,C}(s,w)=B_{\chi_\sigma,C}(s)Z_{\sigma,C}(1-s,w+2s-1).
$$
Here $B_{\chi_\sigma,C}$ is holomorphic near $1/2$ and $B_{\chi_\sigma,C}(1/2)=\epsilon_{\sigma,C}$. The identity
$$
 L(s,\pi_E\times\widetilde\pi_E)=\zeta(s)L(s,\Sym^2\pi_E)
$$
and the simple pole with positive residue of the Rankin--Selberg function at $s=1$ show that $L(s,\Sym^2\pi_E)$ is regular and positive there, also in the case of complex multiplication. For $s\ne1/2$ near $1/2$, \eqref{resclass} and the functional equation give the two principal parts. Subtracting them, we obtain a function holomorphic near $(1/2,1)$, that is 
$$
 Z_{\sigma,C}(s,w)-\frac{A_E(s)}{|G_S|(w-1)}
 -\frac{B_{\chi_\sigma,C}(s)A_E(1-s)}{|G_S|(2s+w-2)}.
$$
Indeed, multiplying this difference by $(w-1)(2s+w-2)$ gives a holomorphic function by Lemma \ref{continuation}. This product vanishes on each hyperplane away from their intersection and hence on both hyperplanes. In the local coordinates $w-1$ and $2s+w-2$ it is therefore divisible by their product. We may now set $s=1/2$, obtaining
\begin{equation}\label{twopoles}
 \Res_{w=1}Z_{\sigma,C}(\tfrac12,w)
 =\frac{1+\epsilon_{\sigma,C}}{|G_S|}A_E(\tfrac12).
\end{equation}

We pair $(\sigma,C)$ with $(-\sigma,[-1]C)$. As in the proof of Lemma \ref{continuation}, put $\delta=(\frac{-1}{n_0})$, $d_0=\delta n_0$ and $F=E^{(\sigma\delta)}$. The pairing changes $\delta$ to $-\delta$ and fixes both $F$ and $[d_0]=[\delta]C$. In particular $\chi_{d_0}(p)$ is unchanged at every $p\in S$, including $2$. Thus, we have 
$$
 \epsilon_{\sigma,C}=\epsilon(F)\,\delta
 \prod_{p\in S}\chi_{d_0}(p)^{v_p(N_F)}
 =-\epsilon_{-\sigma,[-1]C}.
$$
Combining \eqref{Zscalar} and \eqref{twopoles}, we obtain
$$
 \kappa_E=\frac{A_E(1/2)}{2|G_S|}
 \sum_{\sigma=\pm1}\sum_{C\in G_S}(1+\epsilon_{\sigma,C})=A_E(1/2).
$$

We finally prove the lower bound in \eqref{kappa}. Since $\pi_E$ has trivial central character, we have $\Sym^2\pi_E=\Ad\pi_E$. Write $N'$ for the conductor of $\Sym^2\pi_E$. By Watkins \cite[Lemma 3.4]{Watkins} we have $N'\le N^2$ and, for $N'\ge142$, we have 
$$
 L(1,\Sym^2\pi_E)\ge\frac{0.033}{\log N'}\gg_\delta N^{-\delta/2}.
$$
Suppose now that $N'<142$. For $p>142$, the symmetric square of the $\ell$-adic Tate module, $\ell\ne p$, is unramified. The kernel of $\Sym^2$ on $\mathrm{GL}_2$ is $\{\pm I\}$. Thus at any such prime of bad reduction inertia acts through a non-trivial quadratic character. It is the unique such character since wild inertia is pro-$p$ and tame inertia is procyclic. Twisting by the product of all these primes kills the inertia action there and does not introduce ramification at any other prime $p>142$. By the N\'eron--Ogg--Shafarevich criterion the resulting curve has good reduction outside the fixed set of primes at most $142$. It has the same symmetric square as $E$. Shafarevich's finiteness theorem and the positivity just proved now give a uniform positive lower bound in this case.

The local factors of the normalised symmetric square have degree at most three and inverse roots of modulus at most one. These roots occur in conjugate pairs or are real. Therefore, it follows that
$$
 \prod_{p\in S}\bigg((1-p^{-1})L_p(1,\Sym^2\pi_E)^{-1}\bigg)
 \ge\prod_{p\in S}(1-p^{-1})^4\gg_\delta N^{-\delta/2}.
$$
The last bound follows from $(1-p^{-1})^{-4}\le16$ and the estimate for $K^{|S|}$ above. This proves \eqref{kappa}. Since $D(1/2,w)=w^2(1-w)^2$, Lemma \ref{continuation} gives the remaining assertions.
\end{proof}

\subsection{Proof of Theorem \ref{thm:twist}}\label{sec:moment}
Put
$$
 \widehat h(w)=\int_0^\infty h(y)y^{w-1}dy.
$$
Write $d=\sigma n_0$ with $n_0=|d|$. In the proof of Lemma \ref{continuation} we now have $\xi=\chi_\sigma$, so $F$ is $E$ or $E^{(-1)}$. These curves have the same conductor exponents at odd primes, and both exponents at $2$ are at most $8$. Thus $N_{E^{(d)}}=N_Fn_0^2\asymp Nd^2$.

For any elliptic curve $A$ of conductor $q$ and $0<\nu<1/4$, convexity gives
$$
 |L(A,1)|\ll_\nu q^{1/4+\nu/2}.
$$
Indeed, $L(s,\pi_A)$ is bounded by $\zeta(1+\nu)^2$ on $\Re s=1+\nu$. On $\Re s=-\nu$ its functional equation gives the bound $\ll_\nu q^{1/2+\nu}(1+|\Im s|)^{1+2\nu}$. Apply the Phragm\'en--Lindel\"of principle to $L(s,\pi_A)/(2+s)^2$.

For fixed $E$ we obtain $|\ell_d|\ll_{E,\nu}|d|^{1/2+\nu}$. Hence by \eqref{Pbound} the series \eqref{eq:weyl-double-zeta} at $s=1/2$ converges absolutely for $\Re w>3/2$. It agrees with $\mathcal Z_E(1/2,w)$ first for $\Re w$ sufficiently large by the expansion on $T_a$ in Lemma \ref{continuation}, and then throughout this half-plane by uniqueness.

We apply Mellin inversion on $\Re w=b=7/4$ and move the line to $\Re w=1/2$. For fixed $E$ the horizontal integrals tend to zero by Lemma \ref{residue} and the rapid decay of $\widehat h$. Since $\widehat h(1)=1$, we obtain
$$
 \begin{aligned}
 M(X)&=\frac{1}{2\pi i}\int_{\Re w=b}\mathcal Z_E(\tfrac12,w)\widehat h(w)X^w\,dw\\
 &=\kappa_E X+\frac{1}{2\pi i}\int_{\Re w=1/2}\mathcal Z_E(\tfrac12,w)\widehat h(w)X^w\,dw.
 \end{aligned}
$$
On the new line Hypothesis \ref{hyp:hk} bounds the integral in absolute value by
$$
 \frac{C_\delta}{2\pi}N^\delta X^{1/2}
 \int_{\BR}|\widehat h(1/2+it)|(1+|t|)^{A_\delta}\,dt.
$$
The integral over $t$ depends only on $\delta$ and $h$. Thus, uniformly in $E$ and $X>0$, we have 
\begin{equation}\label{moment}
 M(X)=\kappa_E X+O_{\delta,h}(N^\delta X^{1/2}).
\end{equation}

Let $\eta>0$ be given and put $\delta=\eta/4$. By \eqref{kappa} and \eqref{moment}, there exist positive constants $k_\delta$ and $K_{\delta,h}$, independent of $E$, such that
$$
 \kappa_E\ge k_\delta N^{-\delta},\ \ |M(X)-\kappa_E X|\le K_{\delta,h}N^\delta X^{1/2}.
$$
We now take
$$
 X=\max\{1,(2K_{\delta,h}/k_\delta)^2\}N^{4\delta}.
$$
It follows that $M(X)\ge\kappa_E X/2$. Thus, by \eqref{Wbound} and \eqref{maximum}, there exists a pair $(d,m)$ with $a_{d,m}(X)>0$ such that
$$
 \ell_d\gg_{\delta,h} N^{-\delta}.
$$
The support of $h$ gives $|d|\le |d|m^2<2X$. We now suppress the dependence on the fixed function $h$.

It remains to take account of the Euler factors at $S$. Since $(d,2N)=1$, the Euler factor of $L(E^{(d)},1)$ is $1$ or $(1\pm p^{-1})^{-1}$ at any odd prime $p\mid N$. At $2$ the factor lies between $2/5$ and $2$. Indeed, in the case of good reduction it is $2/\#E^{(d)}(\BF_2)$ with $1\le\#E^{(d)}(\BF_2)\le5$ by the Hasse bound, and in the other cases it is $1$ or $(1\pm 1/2)^{-1}$. Hence
\begin{equation}\label{restore}
 \prod_{p\in S}L_p(\tfrac12,\pi_E\otimes\chi_d)
 \ge\frac25\prod_{\substack{p\mid N\\p>2}}(1+p^{-1})^{-1}\gg_\delta N^{-\delta}.
\end{equation}
The last estimate follows as in Lemma \ref{residue}. Since $4\delta=\eta$, we have $|d|\ll_\eta N^\eta$. Combining \eqref{restore} with the lower bound for $\ell_d$, we obtain
$$
 L(E^{(d)},1)\gg_\eta N^{-2\delta}\ge N^{-\eta}.
$$
This proves Theorem \ref{thm:twist}.

\subsection{A series of Rankin--Selberg type}\label{sec:RS}

Goldfeld--Szpiro \cite[proof of Theorem 2]{GS} consider a first moment over twists of prescribed parity and conductor at most $N^\eta$ under the Riemann hypothesis for the corresponding Rankin--Selberg zeta functions. See also de Weger \cite[Conjecture 7 and equations (5)--(6)]{deWeger}.

For Frey curves the following first-moment hypothesis also suffices for \eqref{smalltwist}. Suppose that for each $\eta>0$ there exist $A_\eta\ge1$ and $m_\eta>0$
such that, for every Frey curve of conductor $N$, with $X=A_\eta N^\eta$,
$$
 \sum_{\substack{0<|d|\le X\\d\ \text{squarefree}}}L(E^{(d)},1)\ge m_\eta XN^{-\eta}.
$$
There are at most $2X$ terms. Hence some nonzero squarefree integer $d$ satisfies
$$
 |d|\le A_\eta N^\eta,\ \ L(E^{(d)},1)\ge (m_\eta/2)N^{-\eta}.
$$
This deduction is independent of the BSD formula. Here $d$ need not be prime to $2N$. Under Hypothesis \ref{hyp:bsd} the same $d$ satisfies all three inequalities in \eqref{BSDbound}.

For elliptic curves we may also formulate Hypothesis \ref{hyp:hk} in terms of a series of Rankin--Selberg type. The connection with this series comes from \eqref{squares}. Taking the last square at each prime power dividing $m$ exactly, we put
$$
 Q_{d,m}=\prod_{p^j\Vert m}\bigg(\lambda_{p,j}
 -\frac{\chi_d(p)}{\sqrt p}\lambda_{p,j-1}\bigg)^2.
$$
In particular, $Q_{d,1}=1$. Replacing $P_{d,m}(1/2)$ by $Q_{d,m}$ in \eqref{eq:weyl-double-zeta}, we define, for $\Re w$ sufficiently large, we have
\begin{equation}\label{RSseries}
 \mathcal R_E(w)=\frac12
 \sum_{\substack{d\ne0\ \text{squarefree},\ m\ge1\\(dm,2N)=1}}
 \frac{L^S(\tfrac12,\pi_E\otimes\chi_d)Q_{d,m}}{(|d|m^2)^w}.
\end{equation}

It follows immediately from \eqref{squares} that
\begin{equation}\label{PQ}
 P_{d,m}(\tfrac12)=\sum_{r\mid m}Q_{d,r},\ \ 0\le Q_{d,m}\le P_{d,m}(\tfrac12)\le\tau(m)^5.
\end{equation}

Writing $\zeta^S(s)=\zeta(s)\prod_{p\in S}(1-p^{-s})$, we obtain
\begin{equation}\label{RSfactor}
 \mathcal Z_E(\tfrac12,w)=\zeta^S(2w)\mathcal R_E(w).
\end{equation}
Indeed, \eqref{squares} applies also for $p\mid d$, with $\gamma=0$, so \eqref{PQ} holds even when $(d,m)>1$. For $\Re w>3/2$ both series converge absolutely by \eqref{PQ} and the absolute convergence established in Section \ref{sec:moment}. Substituting \eqref{PQ} in \eqref{eq:weyl-double-zeta} and writing $m=rl$ gives the factor $\sum_{(l,2N)=1}l^{-2w}=\zeta^S(2w)$. This proves \eqref{RSfactor} and gives the meromorphic continuation of $\mathcal R_E$ by Lemma \ref{continuation}.

On $\Re w=1/2$ the function $\zeta^S(2w)$ has no zeros \cite[Chapter III]{Titchmarsh} and has a simple pole at $w=1/2$. Thus $\mathcal R_E$ is holomorphic on this line by Lemma \ref{residue}. Comparing Laurent expansions at $w=1/2$ gives
\begin{equation}\label{RSzero}
 \mathcal R_E(\tfrac12)=0,\ \ \mathcal Z_E(\tfrac12,\tfrac12) =\frac12\bigg(\prod_{p\in S}(1-p^{-1})\bigg)\mathcal R'_E(\tfrac12).
\end{equation}

We now state the alternative form of Hypothesis \ref{hyp:hk}.
\begin{hyp}[Lindel\"of bound of Rankin--Selberg type]\label{hyp:rs}
For any $\varepsilon>0$, there exist constants $D_\varepsilon>0$ and $B_\varepsilon\ge0$, depending only on $\varepsilon$, such that for all elliptic curves $E$ defined over $\BQ$, we have
\begin{equation}\label{RSbound}
 |\mathcal R_E(\tfrac12+it)|\le D_\varepsilon N^\varepsilon(1+|t|)^{B_\varepsilon}
 \ \ (t\in\BR).
\end{equation}
\end{hyp}

The weight $Q_{d,m}$ also arises from the Hecke relations for forms of weight $3/2$. Let $g(z)=\sum_{n\ge1}b_g(n)e^{2\pi inz}$ be a cusp form of weight $3/2$. In our normalisation the Rankin--Selberg series considered by Goldfeld--Szpiro \cite[pp. 76--77]{GS} is
$$
 D_g(w)=\sum_{n\ge1}\frac{|b_g(n)|^2}{n^{w+1/2}}.
$$
Suppose that $g$ has trivial character and level supported on $S$. Assume that $g$ corresponds to $E$ under the Shimura correspondence \cite{Shimura}, with $T(p^2)g=\sqrt p\,\lambda_{p,1}g$ for all $p\notin S$. For $d<0$ with $(d,2N)=1$, let $D$ be the discriminant of $\chi_d$. Since $p^2\nmid D$ for $p\notin S$, the Hecke relation gives
$$
 \frac{b_g(|D|p^{2j})}{p^{j/2}}
 =b_g(|D|)\bigg(\lambda_{p,j}-\frac{\chi_d(p)}{\sqrt p}\lambda_{p,j-1}\bigg).
$$
Fix a local square class $C$ on which Waldspurger's formula \cite{Waldspurger} takes the form 
$$
|b_g(|D|)|^2/\sqrt{|D|}=c_{E,g,C}L(E^{(d)},1)
$$ 
with $c_{E,g,C}>0$. For $(m,2N)=1$, we apply the Hecke relation successively at the prime factors of $m$, it follows that
$$
 \frac{|b_g(|D|m^2)|^2}{\sqrt{|D|m^2}}
 =\frac{|b_g(|D|)|^2}{\sqrt{|D|}}Q_{d,m}
 =c_{E,g,C}L(E^{(d)},1)Q_{d,m}.
$$
Both $g$ and $c_{E,g,C}$ may depend on $C$.

For $d>0$ the same comparison applies whenever such a form is available for $E^{(-1)}$ and the class of $-d$. Indeed, $(E^{(-1)})^{(-d)}\simeq E^{(d)}$ and for $p\notin S$, we have 
$$
 \lambda_{p,j}(E^{(-1)})=\chi_{-1}(p)^j\lambda_{p,j}(E).
$$
On squaring the local factors we obtain
$$
 Q_{-d,m}(E^{(-1)})=Q_{d,m}(E).
$$
In both cases $D$ is the discriminant of $\chi_{-|d|}$, so that $|D|/|d|$ is $1$ or $4$. To compare the weights, note that
$$
 \frac{L^S(\tfrac12,\pi_E\otimes\chi_d)}{(|d|m^2)^w}
 =\bigg(\frac{|D|}{|d|}\bigg)^w
 \frac{L(E^{(d)},1)}{(|D|m^2)^w}
 \prod_{p\in S}L_p(\tfrac12,\pi_E\otimes\chi_d)^{-1}.
$$
This comparison motivates \eqref{RSseries}. Hypothesis \ref{hyp:rs} concerns $\mathcal R_E(w)$ uniformly in $E$ and does not follow from a bound for a single $D_g(w)$ with $g$ fixed.

\subsection{Equivalence of the two Lindel\"of-type bounds}
The factor $\zeta^S(2w)$ in \eqref{RSfactor} has a pole at $w=1/2$. Although $\mathcal R_E(1/2)=0$, we need to bound the product uniformly in $E$ as $w$ approaches $1/2$ on the critical line.

\begin{prop}\label{equivalence}
Hypotheses \ref{hyp:hk} and \ref{hyp:rs} are equivalent. The same holds if both are restricted to any given family of elliptic curves over $\BQ$.
\end{prop}
\begin{proof}
We use the classical bounds for $\zeta(s)$ and $1/\zeta(s)$ on $\Re s=1$ (see \cite[Chapter III]{Titchmarsh}). For any $\delta>0$ and $t\ne0$, they show that
$$
 |\zeta^S(1+2it)|\ll_\delta N^\delta\big(|t|^{-1}+\log(3+|t|)\big),\quad \frac1{|\zeta^S(1+2it)|}\ll_\delta N^\delta\log^A(3+|t|),
$$
where $A$ is absolute. Indeed, both the product of the omitted factors and its reciprocal are bounded in modulus by $\prod_{p\in S}(1-p^{-1})^{-1}\ll_\delta N^\delta$. At $t=0$ the reciprocal of $\zeta^S(1+2it)$ extends with value zero. Assuming Hypothesis \ref{hyp:hk}, for $t\ne0$, we obtain from \eqref{RSfactor} that
$$
 |\mathcal R_E(\tfrac12+it)|\ll_\delta N^{2\delta}(1+|t|)^{A_\delta}\log^A(3+|t|).
$$
Taking $\delta=\varepsilon/2$, we obtain \eqref{RSbound} for $t\ne0$. For $t=0$ it follows at once from \eqref{RSzero}.

Conversely, assume Hypothesis \ref{hyp:rs}. Multiplication by $\zeta^S(1+2it)$ costs a factor $1/|t|$ near $t=0$. We first establish a bound on either side of the critical line. We claim that, with $B=10$, we have 
\begin{equation}\label{coarse}
 |\mathcal Z_E(\tfrac12,w)|\ll N^B(1+|\Im w|)^B
\end{equation}
for $\Re w=-\tfrac34\ \hbox{or}\ \tfrac74$.

We use the maximum norm on vectors and the maximum absolute row sum on matrices. In the expansion over $n_0,m$ preceding \eqref{interchange}, the conductor of the twist is $Qn_0^2\ll N^2n_0^2$ by Lemma \ref{continuation}. Taking $\nu=1/8$ in the unconditional convexity estimate of Section \ref{sec:moment} and omitting the Euler factors at $S$, we get
$$
 |L^S(\tfrac12,\pi_F\otimes\chi_{d_0})|
 \ll (N^2n_0^2)^{5/16}\prod_{p\in S}(1+p^{-1/2})^2\ll N n_0^{5/8}.
$$
Here we used the estimate for $K^{|S|}$ in Section \ref{sec:residue}, which applies also to $K^{|S|}|G_S|$ since $|G_S|=2^{|S|+1}$. The proof of Lemma \ref{positive} applies with $\gamma=\xi(p)\chi_{n_0}(p)$. Thus at $s=1/2$ the expansion converges absolutely for $\Re w>13/8$ and agrees with the continuation by uniqueness. Thus on $\Re w=7/4$, we have 
$$
 \|\boldsymbol Z(\tfrac12,w)\|_\infty
 \ll N\sum_{n_0,m\ge1}\frac{\tau(m)^5}{n_0^{9/8}m^{7/2}}\ll N.
$$

On $\Re w=-3/4$, we use
$$
 (\tfrac12,w)\xrightarrow{b}(w,1-w)\xrightarrow{a}(1-w,w)
 \xrightarrow{b}(\tfrac12,1-w).
$$
Hence $$\boldsymbol Z(\tfrac12,w)=M_b(w)M_a(w)M_b(w)\boldsymbol Z(\tfrac12,1-w).
$$ 
For an Euler factor of degree at most $j$, we have
$$
 \bigg|\frac{L_p(1-w)}{L_p(w)}\bigg|
 \le\bigg(\frac{1+p^{3/4}}{1-p^{-7/4}}\bigg)^j.
$$
Put $T=1+|\Im w|$. We take $j=2$ for $M_a(w)$ and $j=1$ for $M_b(w)$ in the above estimate. Since $Q\ll N^2$ and $Q'\le 8N$, it follows from the matrix formulae in the proof of Lemma \ref{continuation} and Stirling's formula that
$$
 \begin{aligned}
 \|M_a(w)\|_\infty&\ll_\nu N^{5/2+3/2+\nu}T^{5/2},\\
 \|M_b(w)\|_\infty&\ll_\nu N^{5/4+3/4+\nu}T^{5/4}.
 \end{aligned}
$$

Indeed, $\prod_{p\in S}p\le 2N$ and each row sum is at most $|G_S|$ times the largest of the corresponding factors $B_{\xi,C}$ or $A_{\psi,C}$. The product gives 
$$
\|\boldsymbol Z(1/2,w)\|_\infty\ll_\nu N^{9+3\nu}T^5
$$ 
after including the right boundary estimate. Taking $\nu=1/4$ and using \eqref{Zscalar} proves \eqref{coarse}.

Let $\delta>0$ and put
$$
 F_E(w)=e^{(w-1/2)^2}(w-1/2)w^2(1-w)^2\mathcal Z_E(\tfrac12,w).
$$
By Lemma \ref{continuation}, $F_E$ is holomorphic and bounded on $-3/4\le\Re w\le7/4$ for each fixed $E$, since $|e^{(w-1/2)^2}|\le e^{25/16-(\Im w)^2}$. By \eqref{coarse} on the outer lines and \eqref{RSfactor}, \eqref{RSbound} on the middle line, we obtain
$$
 \sup_{\Re w=\sigma}|F_E(w)|\ll_\delta
 \begin{cases}
 N^{10},&\sigma=-3/4,\ 7/4,\\
 N^{2\delta},&\sigma=1/2.
 \end{cases}
$$
Indeed, $|t\zeta^S(1+2it)|\ll_\delta N^\delta(1+|t|)^2$ for $t\ne0$ and $F_E(1/2)=0$. Applying Hadamard's  three-lines theorem on either side of $\Re w=1/2$, for $x=|\Re w-1/2|$, we obtain
$$
 |F_E(w)|\ll_\delta N^{2\delta(1-4x/5)+8x}\le N^{2\delta+8x}.
$$
The implied constant depends only on the three boundary estimates and is independent of $E$.

Take $r=\min\{1/4,\delta/8\}$. On $|w-1/2|=r$ the factor multiplying $\mathcal Z_E(1/2,w)$ has modulus $\gg r$. By Lemma \ref{residue}, $\mathcal Z_E(1/2,w)$ is holomorphic throughout this disc. The maximum modulus principle therefore gives
$$
 \max_{|w-1/2|\le r}|\mathcal Z_E(\tfrac12,w)|
 \ll_\delta r^{-1}N^{2\delta+8r}\ll_\delta N^{3\delta}.
$$
This covers all $|t|\le r$, including $t=0$. For $|t|\ge r$, we have directly from \eqref{RSfactor} that
$$
 |\mathcal Z_E(\tfrac12,\tfrac12+it)|\ll_\delta N^{2\delta}(1+|t|)^{B_\delta+1}.
$$
Taking $\delta=\varepsilon/3$ in the last two inequalities, we obtain Hypothesis \ref{hyp:hk}. The proof uses the assumed estimate only for the curve $E$ under consideration. Thus the equivalence also holds for any fixed subfamily.
\end{proof}

It follows from Proposition \ref{equivalence} that Hypotheses \ref{hyp:bsd} and Hypotheses \ref{hyp:rs} also imply the $abc$ conjecture.

\section{A conditional proof of the \texorpdfstring{$abc$}{abc} conjecture}\label{sec:abc}

For the Frey curve attached to $a+b=c$ we choose a twist as in Theorem \ref{thm:twist}. Under Hypothesis \ref{hyp:bsd} we use the real period of this twist to turn the lower bound for its central $L$-value into an upper bound for $c$ in terms of $R$. We then show how the exponent in the resulting bound for $c$ depends on the exponent of $N$ in \eqref{eq:weyl-uniform-bound}.

\subsection{The Frey curve and the \texorpdfstring{$abc$}{abc} conjecture}

Let $E$ be the Frey curve $y^2=x(x-a)(x+b)$ of conductor $N$. For a nonzero squarefree integer $d$, let $E^{(d)}$ be its quadratic twist $y^2=x(x-da)(x+db)$, and write $N_d$ for its conductor. For each Frey curve and each $\eta>0$ we shall use \eqref{bsd} and the bound for the order of the Tate--Shafarevich group on just one twist. We do not require $d$ to be prime to $2N$.

\begin{thm}\label{abc}
Assume the Birch--Swinnerton-Dyer formula \eqref{bsd}. Suppose that for every $\eta>0$ and every Frey curve $E$ there is a nonzero squarefree integer $d=d(E,\eta)$ such that
\begin{equation}\label{BSDbound}
     |d|\ll_\eta N^\eta,\ \ L(E^{(d)},1)\gg_\eta N^{-\eta},\ \ \#\Sha(E^{(d)}/\Q)\ll_\eta N_d^{1/2+\eta}.
\end{equation}
Then $c\ll_\varepsilon R^{1+\varepsilon}$ for every $\varepsilon>0$.
\end{thm}

\begin{proof}
Fix $0<\eta<1/6$ and choose $d$ as in \eqref{BSDbound}.
Let $\Omega_d$ be the real period of the minimal model of $E^{(d)}$ and let $c_p(E^{(d)})$ be the Tamagawa number at $p$. By the results of de Weger \cite{deWeger}, we have
$$
N\asymp R,\ \ N_d\ll Nd^2,\ \ \Omega_d\ll \frac{\log(2c)}{\sqrt{|d|c}},
$$
and
$$\prod_p c_p(E^{(d)}) \ll_\delta |\Delta_{\min}(E^{(d)})|^\delta$$
for every $\delta>0$. Since
$$
|\Delta_{\min}(E^{(d)})|\le16d^6(abc)^2\le16(dc)^6,
$$
we have
$$\log(2c) \prod_p c_p(E^{(d)}) \ll_\eta(|d|c)^\eta.$$
We then obtain
$$
L(E^{(d)},1)=\frac{\#\Sha(E^{(d)}/\Q) \ \Omega_d \prod_p c_p(E^{(d)})}{(\#E^{(d)}(\Q)_{\rm tors})^2}
 \ll_\eta (|d|c)^{-1/2+\eta}(Nd^2)^{1/2+\eta}.
$$
Hence, in view of \eqref{BSDbound}, we obtain
$$
N^{-\eta} \ll_\eta N^{1/2+\eta}c^{-1/2+\eta}|d|^{1/2+3\eta} \ll_\eta N^{1/2+3\eta/2+3\eta^2} c^{-1/2+\eta}.
$$
Thus
$$
c\ll_\eta R^{(1+5\eta+6\eta^2)/(1-2\eta)}.
$$
The exponent tends to $1$ as $\eta\to0^+$.
\end{proof}

In view the above result, we now can prove our main theorem.
\begin{proof}[Proof of Theorem \ref{thm:abc}]
Apply Theorem \ref{thm:twist} under Hypothesis \ref{hyp:hk} to each Frey curve $E$. For the resulting $d$ we have $L(E^{(d)},1)>0$. Both \eqref{bsd} and the last bound in \eqref{BSDbound} therefore follow from Hypothesis \ref{hyp:bsd} for this same $E^{(d)}$. Theorem \ref{abc} gives the assertion.
\end{proof}

\begin{remark}
In Theorem \ref{thm:abc}, we may replace the bound for $|\Sha|$ in Hypothesis \ref{hyp:bsd} by the following variant of Goldfeld's Conjecture II \cite[\S{} 4]{Goldfeld}. For some fixed $u>0$, put $Y=N^u$ and assume that, for every $\delta>0$, we have 
$$
 \sum_{\substack{0<|d|<Y,\ d\ \text{squarefree}\\(d,2N)=1,\ \rank E^{(d)}(\BQ)=0}}
 |\Sha(E^{(d)})|\ll_{u,\delta}N^{1/2+\delta}Y^{3/2}
$$
uniformly for Frey curves. Goldfeld's conjecture has $Y$ in place of $Y^{3/2}$.

Indeed, put $X=Y/2$ and choose $T$ with $\sum_{m>T}\tau(m)^5/m^2<1/4$. Since $\ell_d\ge0$ by \eqref{bsd} and \eqref{restore}, the terms with $m>T$ in $M(X)$ contribute at most
$$
 \sum_{T<m<\sqrt{2X}}\tau(m)^5M(X/m^2)
 \le \tfrac14\kappa_E X+O_\delta(N^\delta X^{1/2+\delta})
$$
by \eqref{Pbound} and \eqref{moment}. For $0<\delta<\min\{1/4,u/8\}$ the error is $o(\kappa_E X)$ by \eqref{kappa}. Thus the terms with $m\le T$ contribute $\gg\kappa_E X$, with $|d|\asymp_T Y$ and $|d|<Y$. Each $d$ occurs $O_T(1)$ times and only twists of rank zero contribute. By \eqref{restore}, \eqref{bsd} and the period and Tamagawa estimates in Theorem \ref{abc}, we have 
$$
 N^{-\delta}Y\ll_{u,\delta}\kappa_E X
 \ll_{u,\delta}N^\delta(cY)^{-1/2+\delta}N^{1/2+\delta}Y^{3/2}.
$$
Hence $c^{1/2-\delta}\ll_{u,\delta}N^{1/2+(3+u)\delta}$, which gives the $abc$ conjecture since $N\asymp R$. For bounded $N$ the assertion follows from the $S$-unit theorem.
\end{remark}

\begin{remark}
In some examples, taking $d=-1$ is enough for Theorem \ref{abc}. For example, we consider the equation $x^4+y^2=z^2$. The primitive solution $3^4+40^2=41^2$ illustrates the choice of the twist in \eqref{BSDbound}. The associated Frey curve
$$
E:\ Y^2=X(X-81)(X+1600)
$$
has conductor $9840$ and analytic rank one, so $L(E,1)=0$. Taking $d=-1$, we obtain the twist curve 
$$
E^{(-1)}:\ Y^2=X(X+81)(X-1600),
$$
which has conductor $1230$ and analytic rank zero. For $E^{(-1)}$, we have
$$
L(E^{(-1)},1)/\Omega_{E^{(-1)}}=8,
$$
and the rational torsion subgroup has order $8$. The product of the Tamagawa numbers is $128$. Since $E^{(-1)}$ has small conductor, the Birch--Swinnerton-Dyer formula for $E^{(-1)}$ is true. Hence
$$
\#\Sha(E^{(-1)}/\mathbb Q)
=\frac{L(E^{(-1)},1)}{\Omega_{E^{(-1)}}} \cdot \frac{8^2}{128}=4.
$$
Since $|d|=1$, $L(E^{(-1)},1)>2$ and $4<\sqrt{1230}$, this twist satisfies all three inequalities in \eqref{BSDbound} for every $\eta>0$, with each implied constant equal to $1$ in this example.
\end{remark}

\subsection{The exponent in the Lindel\"of-type bound}
We end this paper by considering to what extent the conclusion of Theorem \ref{thm:abc} depends on the exponent of $N$ in Hypothesis \ref{hyp:hk}. We continue to assume Hypothesis \ref{hyp:bsd}. From this view, we can see that the conductor aspect is crucial, whereas in the $t$-aspect any fixed polynomial bound suffices.

Suppose now that, for some fixed $\theta\ge0$ and any $\delta>0$, there exists $A_{\theta,\delta}\ge0$ such that, uniformly for Frey curves and $t\in\BR$, we have
\begin{equation}\label{theta}
 |\mathcal Z_E(\tfrac12,\tfrac12+it)|
 \ll_{\theta,\delta}N^{\theta+\delta}(1+|t|)^{A_{\theta,\delta}}.
\end{equation}
The analogous bound for $\mathcal R_E(1/2+it)$, with a possibly different exponent of $1+|t|$, is equivalent to \eqref{theta}. Indeed, dividing both series by $N^\theta$ preserves \eqref{RSfactor} and the bound \eqref{coarse}, so the proof of Proposition \ref{equivalence} applies. As in the proof of Theorem \ref{thm:twist}, we obtain
$$
 M(X)=\kappa_E X+O_{\theta,\delta,h}(N^{\theta+\delta}X^{1/2}).
$$
Taking $\delta=\eta/4$ and $X$ to be a sufficiently large constant multiple of $N^{2\theta+4\delta}$, we obtain a $d$ such that
$$
 |d|\ll_{\theta,\eta} N^{2\theta+\eta},\ \ L(E^{(d)},1)\gg_{\theta,\eta} N^{-\eta}.
$$
On applying \eqref{bsd} to $E^{(d)}$ as in the proof of Theorem \ref{abc}, we have
$$
 c^{1/2-\eta}\ll_{\theta,\eta} N^{1/2+2\eta}|d|^{1/2+3\eta}
 \ll_{\theta,\eta}N^{1/2+2\eta+(2\theta+\eta)(1/2+3\eta)}.
$$
Hence, for any $\varepsilon>0$, we have 
\begin{equation}\label{thetaabc}
 c\ll_{\theta,\varepsilon} R^{1+2\theta+\varepsilon}.
\end{equation}
In particular, we recover the $abc$ conjecture when $\theta=0$. For $\theta<1/10$ the exponent $1+2\theta$ is smaller than $6/5$.

We shall show that one can take $\theta=7/8$ in \eqref{theta}, or $\theta=1/2$ if one assumes the generalised Riemann hypothesis for all quadratic twists of $E$. Let $F$ be the twist of $E$ by a character $\xi\in\widehat G_S$, and write $Q$ for the conductor of $F$. Recall that $E$ has multiplicative reduction at each odd prime $p$ dividing $N$. Thus, at any such prime, we have 
$$
 v_p(Q)=\begin{cases}1,&\xi\ \text{unramified at }p,\\2,&\xi\ \text{ramified at }p.\end{cases}
$$
It follows that $Q\ll N^2$. For $\xi=1$ or $\chi_{-1}$ we have the sharper estimate $Q\ll N$. We first prove that, for any $D\ge1$ and $\nu>0$, we have
\begin{equation}\label{LS}
 \sum_{\substack{D\le d<2D,\ d\ \text{squarefree}\\(d,2N)=1}}
 |L(F^{(d)},1)|\ll_\nu Q^{1/4+\nu}D^{1+\nu}.
\end{equation}
We keep the dependence on $Q$ explicit. Split the sum according to $\sigma=(\frac{-1}d)$. For each of the two signs put
$$
 d_0=\sigma d,\ \ F_\sigma=F^{(\sigma)},\ \ Q_\sigma=N_{F_\sigma}.
$$
Then $F^{(d)}\simeq F_\sigma^{(d_0)}$ and $(d_0,2Q_\sigma)=1$. Since $F_\sigma$ and $F$ have the same conductor exponents at all odd primes, $Q_\sigma\asymp Q$. In particular, this covers $d\equiv3\mod4$ even when twisting by $-1$ changes the conductor at $2$.

Write $\lambda_\sigma(n)$ for the coefficients of $L(s,\pi_{F_\sigma})$, so that $|\lambda_\sigma(n)|\le\tau(n)$. Since $\chi_{d_0}(n)=(\frac nd)$, the functional equation of the twist gives
$$
 L(F^{(d)},1)=(1+\epsilon(F^{(d)}))
 \sum_{n\ge1}\frac{\lambda_\sigma(n)}{\sqrt n}\bigg(\frac nd\bigg)
 \exp\bigg(-\frac{2\pi n}{d\sqrt{Q_\sigma}}\bigg).
$$
Indeed, shift the line of integration in
$$
 \frac{1}{2\pi i}\int_{\Re z=1}
 \bigg(\frac{d\sqrt{Q_\sigma}}{2\pi}\bigg)^z
 \Gamma(1+z)L(1/2+z,\pi_{F^{(d)}})\frac{dz}{z}
$$
to $\Re z=-1$. The residue is $L(F^{(d)},1)$ and the functional equation changes the new integral into $-\epsilon(F^{(d)})$ times the original one. Now use $\Gamma(1+z)/z=\Gamma(z)$ and Mellin inversion.

Let $H=D\sqrt{Q_\sigma}$ and write $\sum_d'$ for the sum in \eqref{LS} with $\sigma$ fixed. By partial summation its contribution is
$$
 \ll\frac1H\int_1^\infty e^{-\pi x/H}\sum_d'|S_d(x)|\,dx,\ \ 
 S_d(x)=\sum_{n\le x}\frac{\lambda_\sigma(n)}{\sqrt n}\bigg(\frac nd\bigg).
$$
Write $n=2^ja^2r$ with $a,r$ odd and $r$ squarefree. For fixed $j,a$ put $U=x/(2^ja^2)$ and $c_r=\lambda_\sigma(2^ja^2r)/\sqrt r$. The factor $(\frac{2^ja^2}d)$ has modulus at most one. For $U\ge1$ we have $\sum_{r\le U}|c_r|^2\ll_\varepsilon x^\varepsilon$. By Cauchy's inequality and the quadratic large sieve of Heath-Brown \cite[Theorem 1]{HB}, we have 
$$
 \sum_d'\bigg|\sum_{\substack{r\le U\\r\ \text{odd, squarefree}}}
 c_r\bigg(\frac rd\bigg)\bigg|
 \ll_\varepsilon (Dx)^\varepsilon\sqrt{D(D+U)}.
$$
Summing with weights $2^{-j/2}a^{-1}$ costs at most $O(\log(2x))$. Thus, on adjusting $\varepsilon$, we obtain
$$
 \sum_d'|S_d(x)|\ll_\varepsilon (Dx)^\varepsilon\sqrt{D(D+x)}.
$$
The integral is therefore $\ll_\varepsilon(DH)^\varepsilon\sqrt{D(D+H)}$. Since $H\asymp D\sqrt Q$, taking $\varepsilon=\nu/2$ proves \eqref{LS}.

Let $0<\rho<1/4$ and $0<\nu<\rho/2$. On $\Re w=1+\rho$ we sum the first expansion at $s=1/2$ absolutely, using Lemma \ref{positive} for $m$ and \eqref{LS} on dyadic intervals for $d$. Omitting the Euler factors at $S$ introduces a factor $\ll_\nu N^\nu$. Thus, the series is majorised by a constant times
$$
 N^\nu Q^{1/4+\nu}
 \sum_{m\ge1}\frac{\tau(m)^5}{m^{2+2\rho}}
 \sum_{j\ge0}2^{-j(\rho-\nu)}.
$$
It therefore represents the continuation for $\Re w>1$. Since $Q\ll N$ in \eqref{Zscalar} and $Q\ll N^2$ in general, we obtain
$$
 |\mathcal Z_E(\tfrac12,w)|\ll_{\rho,\nu} N^{1/4+O(\nu)}, \quad |Z(\tfrac12,w;\psi,\xi)|\ll_{\rho,\nu} N^{1/2+O(\nu)}.
$$
Under the generalised Riemann hypothesis for all quadratic twists of $E$, Chandee \cite[Corollary 1.1]{Chandee} gives $L(F^{(d)},1)\ll_\nu(Qd^2)^\nu$, since $F^{(d)}$ is itself a quadratic twist of $E$ and its conductor is $\asymp Qd^2$. For bounded conductors the same estimate follows from convexity. Since $2\nu<\rho$, both bounds on the right boundary are then $O_{\rho,\nu}(N^{O(\nu)})$.

We now consider the line $\Re w=-\rho$. As in the proof of Proposition \ref{equivalence}, we have
$$
 \boldsymbol Z(\tfrac12,w)=M_b(w)M_a(w)M_b(w)\boldsymbol Z(\tfrac12,1-w).
$$
In the rows occurring in \eqref{Zscalar} the initial indices are $(1,\chi_\sigma)$. Reading from the left, the three matrices give indices
$$
 (1,\chi_\sigma)\longrightarrow(1,\xi)\longrightarrow(\lambda,\xi)
 \longrightarrow(\lambda,\xi\mu).
$$
Fix an odd prime $p\mid N$. The first Dirichlet character is unramified at $p$. In either Dirichlet equation the local contribution is $\ll_\rho p^\rho$ for an unramified character, by the Euler quotient, and $p^{1/2+\rho}$ in modulus for a ramified character, by the conductor.

Suppose first that $\xi$ is ramified at $p$. In the middle equation the twist of the Steinberg representation has conductor exponent $2$ and Euler factor $1$. Fix all components of $C$ except $C_p$. In the notation of Lemma \ref{continuation} the twist by $\xi\chi_\delta$ is now fixed. The only possible dependence of its further twisted root number on $C_p$ is through $\chi_{d_0}(p)^2=1$. Thus $B_{\xi,C}(w)$ is independent of $C_p$. Summing over $C$ before taking absolute values gives
$$
 \sum_{C\in G_S} B_{\xi,C}(w)\overline{\lambda(C)}=0\ \ (\lambda_p\ne1).
$$
Thus only characters $\lambda$ unramified at $p$ occur in the last Dirichlet functional equation. In the order $M_b,M_a,M_b$ the product of the three local factors is
$$
 \ll_\rho p^\rho\cdot p^{1+2\rho}\cdot p^\rho=p^{1+4\rho}.
$$
Suppose next that $\xi$ is unramified at $p$. The conductor exponent in the middle equation is $1$ and the quotient of the Steinberg Euler factors is bounded since $\rho<1/4$. The last character may now be ramified at $p$. Thus the product is
$$
 \ll_\rho p^\rho\cdot p^{1/2+\rho}\cdot p^{1/2+\rho}
 =p^{1+3\rho}\le p^{1+4\rho}.
$$

At $2$ the conductor exponents are at most $8$ for the elliptic curves and $3$ for the Dirichlet characters. The local quotients are $O_\rho(1)$ by the inverse root bound. As in Proposition \ref{equivalence}, the product of the local implied constants and the number of terms in the matrix expansions are together $\ll_{\rho,\nu}N^\nu$. Multiplication over $p\mid N$ and Stirling's formula now give, for an absolute $B$,
$$
 |\mathcal Z_E(\tfrac12,-\rho+it)|\ll_{\rho,\nu}(1+|t|)^B
 \begin{cases}
 N^{3/2+4\rho+O(\nu)},&\text{unconditionally},\\
 N^{1+4\rho+O(\nu)},&\text{under the above Riemann hypothesis}.
 \end{cases}
$$
In view of Lemma \ref{continuation}, we can now apply the Phragm\'{e}n--Lindel\"of principle in the strip $-\rho\le\Re w\le1+\rho$ to the function
$$
 \frac{w^2(1-w)^2}{(2+w)^{B+5}}\mathcal Z_E(\tfrac12,w).
$$
As in Proposition \ref{equivalence}, the polynomial growth for fixed $E$ suffices. On $\Re w=1/2$ the arithmetic means of the two boundary exponents, apart from $2\rho+O(\nu)$, are respectively
$$
 \theta=\frac12\bigg(\frac14+\frac32\bigg)=\frac78,\ \ \theta=\frac12(0+1)=\frac12.
$$
Taking $\rho$ and then $\nu$ sufficiently small in terms of $\delta$ proves \eqref{theta} with these values of $\theta$. Under Hypothesis \ref{hyp:bsd}, the first estimate gives $c\ll_\varepsilon R^{11/4+\varepsilon}$ by \eqref{thetaabc}. With the additional assumption of the generalised Riemann hypothesis for all quadratic twists of $E$, the second gives $c\ll_\varepsilon R^{2+\varepsilon}$.

\smallskip

\noindent\textbf{Acknowledgements.}
The authors are supported by the National Key Research and Development Program of China (No. 2021YFA1000700), the National Natural Science Foundation of China (Nos. 12631001 \& 123B2001),
and the Key R\&D Program of Shandong Province, China (No. 2026ZLYS01). We used ChatGPT to polish the English in this paper. We take full responsibility for the correctness of its contents. This manuscript is a revised version of the preprint posted on 8 December 2026 at
{\hypersetup{hidelinks}\url{https://mrc.sdu.edu.cn/english/info/1018/1514.htm}}.


\begin{thebibliography}{99}
\setlength{\baselineskip}{10.2pt}

\bibitem{Chandee}
V. Chandee, {\em Explicit upper bounds for $L$-functions on the critical line},
Proc. Amer. Math. Soc. 137 (2009), 4049--4063.

\bibitem{CG}
G. Chinta and P. E. Gunnells,
{\em Weyl group multiple Dirichlet series constructed from quadratic characters},
Invent. Math. 167 (2007), 327--353.

\bibitem{CW}
J. Coates and A. Wiles, {\em On the conjecture of Birch and Swinnerton-Dyer}, Invent. Math. 39 (1977), no. 3, 223--251.

\bibitem{deWeger}
B. M. M. de Weger, $A+B=C$ and big $\Sha$'s,
{\em Quart. J. Math. Oxford Ser. (2)} 49 (1998), 105--128.

\bibitem{DGH}
A. Diaconu, D. Goldfeld, and J. Hoffstein,
{\em Multiple Dirichlet series and moments of zeta and $L$-functions},
Compositio Math. 139 (2003), 297--360.

\bibitem{Dunn}
A. Dunn, {\em On a problem of Hoffstein and Kontorovich},
{arXiv:2007.07765} (2020).

\bibitem{Goldfeld}
D. Goldfeld, Modular forms, elliptic curves and the $ABC$-conjecture, in {\em A Panorama of Number Theory or The View from Baker's Garden}, G. W\"ustholz (ed.), Cambridge University Press, Cambridge, 2002, 128--147.

\bibitem{GS}
D. Goldfeld and L. Szpiro,
{\em Bounds for the order of the Tate--Shafarevich group},
Compositio Math. 97 (1995), 71--87.

\bibitem{Gross}
B. Gross and D. Zagier, {\em Heegner points and derivatives of $L$-series}, Invent. Math. 84 (1986), no. 2, 225--320.

\bibitem{HB}
D. R. Heath-Brown, {\em A mean value estimate for real character sums},
Acta Arith. 72 (1995), 235--275.

\bibitem{HK}
J. Hoffstein and A. Kontorovich,
{\em The first non-vanishing quadratic twist of an automorphic $L$-series},
\\arXiv:1008.0839 (2010).

\bibitem{Kolyvagin}
V. Kolyvagin, {\em Finiteness of $E(\BQ)$ and $\Sha(E, \BQ)$ for a subclass of Weil curves}, Math. USSR-Izv. 32 (1989), 523--541.

\bibitem{LiLiuGoldbach}
J. Li and J. Liu,
{\em A conditional proof of the Goldbach conjecture},
preprint, Shandong University, posted 13 November 2026, {\urlstyle{same}\nolinkurl{https://mrc.sdu.edu.cn/english/info/1018/1514.htm}}.

\bibitem{Murty}
M. Ram Murty,
{\em Bounds for congruence primes},
in Automorphic Forms, Automorphic Representations, and Arithmetic,
Proc. Sympos. Pure Math. 66, Part 1 (1999), 177--192.

\bibitem{Estelle}
J. Oesterl\'e,
{\em Nouvelles approches du ``th\'eor\`eme'' de Fermat},
Ast\'erisque 161--162 (1988), Exp. 694, 165--186.

\bibitem{Pasten}
H. Pasten,
{\em Shimura curves and the abc conjecture},
J. Number Theory 254 (2024), 214--335.

\bibitem{RadSound}
M. Radziwi\l\l{} and K. Soundararajan,
{\em Moments and distribution of central $L$-values of quadratic twists of elliptic curves},
Invent. Math. 202 (2015), 1029--1068.

\bibitem{Shimura}
G. Shimura, {\em On modular forms of half integral weight},
Ann. of Math. (2) 97 (1973), 440--481.
\bibitem{Silverman}
J. H. Silverman, {\em Advanced Topics in the Arithmetic of Elliptic Curves},
Graduate Texts in Math. 151, Springer, New York, 1994.
\bibitem{Titchmarsh}
E. C. Titchmarsh, {\em The Theory of the Riemann Zeta-Function},
second edition, revised by D. R. Heath-Brown, Oxford University Press, 1986.

\bibitem{Vojta}
P. Vojta,
{\em Diophantine Approximation and Value Distribution Theory},
Lecture Notes in Math. 1239, Springer, 1987.

\bibitem{Waldspurger}
J.-L. Waldspurger, {\em Sur les coefficients de Fourier des formes modulaires de poids demi-entier},
J. Math. Pures Appl. (9) 60 (1981), 375--484.

\bibitem{Watkins}
M. Watkins,
{\em Explicit lower bounds on the modular degree of an elliptic curve},
{arXiv:math/0408126} (2004).

\end{thebibliography}
\end{document}